\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage[mathlines]{lineno}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbf Z}
\hypersetup{pdfauthor={Mingxuan Wu}}
\title{Exact Counting and Solution-Preserving Compression for Square Boundary Covers of Grid Graphs}
\author{Mingxuan Wu}
\date{}
\begin{document}
\maketitle
\linenumbers
\begin{abstract}
A square placement is legal if every unit edge of its boundary belongs to a given
grid graph. A cover is a set of distinct legal placements whose boundary union
equals the input edge set; overlaps are allowed. We prove a decision dichotomy:
for side one the problem is polynomial-time solvable, while for every fixed
integer side at least two it is NP-complete on induced grid graphs. When the
common side is part of the input, the exact counts for all budgets can be
computed in time $2^{O(m^{3/4})}\operatorname{poly}(|I|)$, where $m$ is the
number of listed edges; a single budget $K$ takes
$2^{O(K)}\operatorname{poly}(|I|)$. We also give a polynomial-time compression
to an induced grid with at most $16K^2$ unit edges, preserving individual covers
of every size at most $K$. For a fixed number $t$ of allowed lengths, a
comparison-preserving construction yields $O_t(K^{t+1})$ unit edges.
\end{abstract}

\section{Introduction}
Shiota asked about the complexity of geometric graph covering at CCCG 2025
\cite{shiota}. Wu and Pan showed NP-completeness for squares of side two
\cite{wp}. Their reduction constructs a grid graph supported on selected
boundaries of a staggered tiling. We use that support to transfer the hardness
to other fixed sizes, and then address algorithmic and preprocessing questions
for the resulting model. This is an edge-union problem, not a partition into
edge-disjoint cycles and not a problem of covering a point set. Rectangle
borders in spreadsheets allow additional operations and varying shapes
\cite{iwama}; covering points by boundaries of rectangles concerns a different
incidence relation \cite{kundu}.

Our main preprocessing guarantee is a bijection, not just a yes/no
equivalence. Long unit paths between consecutive marked coordinates carry
the same set of legal placements. We compress by preserving these incidence
classes and the exact permitted side-length comparisons, rather than keeping
each of their unit subdivisions. A separate residue-order dynamic program
uses the same axis-aligned structure to count covers without enumerating all
sets of placements.

\paragraph{Input and notation.}
The unit grid has vertex set $\Z^2$ and an edge between points at
Manhattan distance one. Input vertices and edges are listed explicitly,
coordinates and numerical parameters are binary, and $|I|$ is the input bit
length. We delete isolated vertices. An induced grid graph contains every
unit edge between its vertices. Write $m=m_h+m_v$ for the horizontal and
vertical edge counts after deduplication. A legal placement of side $d>0$
is determined by its lower-left vertex; checking its four sides is
polynomial in $|I|$, since $4d>m$ rules out a legal placement on a nonempty
instance. A cover of size $K$ is an unordered set of $K$ distinct legal
placements. The empty input edge set has just the empty cover.
For a finite allowed side set the placement also records its side; sides
larger than $m/4$ can be discarded. Except where stated otherwise, there is
one common side. Finite counting algorithms use integer coefficients and do
not count orders of a cover.

\section{The fixed-side decision dichotomy}
\begin{theorem}
For $d=1$, decision is polynomial-time solvable. For every fixed $d\ge2$,
decision is NP-complete even on induced grid graphs.
\end{theorem}
\begin{proof}
For $d=1$, list all legal cells and inspect the at most two cells that can
cover each edge. An edge with no legal cell rejects the instance. Select
every cell that is the unique possible coverer of any edge. The residual
constraints are exactly edges of a graph on unforced cells, each joining
the two cells adjacent along an uncovered edge. This graph is bipartite by
checkerboard parity. The minimum number of extra cells is its minimum vertex
cover size, given by maximum bipartite matching (K\H{o}nig's theorem).
Every size from the resulting minimum to the total number of legal cells is
feasible: adding a legal unselected cell creates no extra edge. This also
yields an exact counting identity: if $Q$ is the set of all legal cells,
the number of covers of size $K$ is the number of independent sets of size
$|Q|-K$ in the unforced residual graph, including isolated unforced cells.

For hardness use the side-two reduction of Wu and Pan \cite{wp}, not an
arbitrary side-two instance. Its horizontal support is on even rows. In
the open unit band at height $y$ the vertical support is on columns of
parity $\lfloor y/2\rfloor\bmod2$. In particular parallel vertical edges in
the same band never have adjacent source columns. For $d\ge2$ define
\[
\phi(2q)=dq,\qquad \phi(2q+1)=dq+1\quad(q\in\Z).
\]
Map both coordinates by $\phi$ and replace each mapped source edge by the
unit path between its endpoints. The map is increasing, gaps of one source
step expand to $1$ or $d-1$, and $\phi(y)-\phi(x)=d$ precisely when $y-x=2$.
The output remains induced. For a putative horizontal extra adjacency
on a row not in the image, the two vertices must lie in parallel vertical
paths from the same source band. Adjacent image columns force adjacent
source columns, excluded by the parity restriction. On an image row, a
vertex with a nonimage column lies inside an expanded horizontal edge.
A neighbor at distance one along the same row is on this edge unless both
vertices are image points, in which case their preimages are adjacent and
the source is induced. The transposed argument handles vertical adjacency,
using that horizontal source support has no adjacent rows. Thus the
output edge set is exactly the union of the expanded paths.

Both horizontal sides of a legal target square lie on image rows and
both vertical sides on image columns, since all target edges have those
respective supports. Its corners are therefore images of source lattice
points at distance two in each direction. A whole target side exists
exactly when its two source edges exist, since distinct open expanded unit
intervals on a line are disjoint. It follows that legal placements and
their coverage constraints correspond in both directions. In particular
distinctness, exact budget and coverage of the whole edge set are preserved.
For fixed $d$ the explicit expansion has polynomial size. A list of legal
placements is a polynomial-size verifiable certificate, proving membership
in NP.
\end{proof}

\section{Counting: a decomposition and a residue scan}
\begin{theorem}
Given a tree decomposition of the input graph of width $w$, the counts for all
budgets can be computed in time $2^{O(d(w+1))}\operatorname{poly}(|I|)$.
For the same problem an alternative algorithm runs in time
$2^{O(\min(m_h,m_v)/d)}\operatorname{poly}(|I|)$, without a decomposition.
\end{theorem}
\begin{proof}
A vertex belongs to at most $4d$ possible boundaries of side $d$.
Replace each bag by the placements whose boundary meets it. For each
placement the union of the subtrees of its boundary vertices is connected:
its boundary is connected and every boundary edge has its two vertices
together in some original bag. Thus a placement satisfies running
intersection in the new bags. Each original unit edge has a bag containing
all placements that can cover it: expand any bag containing its endpoints.
Assign its Boolean OR constraint to one such bag. Now root the decomposition
and tabulate bag assignments, rejecting those that fail assigned constraints.
Combine children by summing over agreeing assignments on intersections;
each chosen placement contributes one factor $z$ at its highest bag,
so the coefficient of $z^K$ at the root is the count. The new bags have
size at most $4d(w+1)$, and the polynomial degrees and bit lengths of counts
are polynomial in $|I|$. This also supports restrictions forcing individual
placements in or out; iterated conditional counts give ranking or
unranking under a fixed lexicographic order.

For the alternative, partition placement anchors by the residue of their
$x$-coordinate modulo $d$. A vertical edge at column $x$ can only be covered
by anchors whose columns are $x$ or $x-d$, hence by placements in one
residue batch. Fixed-residue bottom sides are disjoint in their unit edges:
on the same row, distinct starts differ by a nonzero multiple of $d$.
Thus each batch contains at most $m_h/d$ variables.

On each maximal horizontal segment $[a,b]$, the chosen length-$d$ intervals
must start at $a$ and $b-d$ at the ends, and consecutive selected starts
must have gap at most $d$. A start is selected if either of its two possible
incident placements is chosen. Split starts by quotient in the Euclidean
division by $d$. Within a quotient block gaps are less than $d$. Between
two consecutive blocks a crossing is possible exactly when a selected
right-block residue is at most a selected left-block residue. This needs
three states under increasing residue order: no right hit seen; a right
hit seen but not yet matched by a left hit; or matched. At equal residues
process the right hit first, or process both jointly. The forced end starts
and all of these interface constraints imply that no interior block
is empty. When the ends lie in a single block there is no interface.
If any maximal segment has length less than $d$ there is no cover.
Otherwise the total number of interfaces is $O(m_h/d)$. For each batch
enumerate its assignments, check its vertical and forced-end constraints,
and update the global ternary state vector and the count polynomial.
Check that every interface is matched at the end. Unused residue batches
need not be listed. Swapping the axes gives the stated minimum.
\end{proof}

\begin{corollary}
With $d$ part of the input, all exact counts take
$2^{O(m^{3/4})}\operatorname{poly}(|I|)$ time. For a single budget $K$ the
exact count takes $2^{O(K)}\operatorname{poly}(|I|)$ time.
\end{corollary}
\begin{proof}
The underlying grid is planar with at most $2m$ nonisolated vertices.
Recursive balanced planar separators \cite{lt} give a constructible
tree decomposition of width $O(\sqrt m)$: along each root-to-leaf path
the separator sizes sum as a geometric series. Choose the smaller of
$O(d\sqrt m)$ and $O(m/d)$, intersecting at $d$ of order $m^{1/4}$.
For budget $K$ reject if $m>4dK$; otherwise the alternative bound is $O(K)$
in the exponent. Neither statement asserts optimality of the bounds.
\end{proof}

For unordered covers with repetitions, a support of size $s\ge1$ contributes
$\binom{K-1}{s-1}$ at total budget $K\ge s$. The above support counts therefore
also determine the repeated count. This identity does not assert that listing
answers for all arbitrarily large repeated budgets has polynomial output length.

\section{A solution-preserving induced-grid compression}
\begin{theorem}
For an explicit grid graph, a common side $d$ and a budget $K$, one can
in polynomial time certify that there is no cover of size at most $K$,
or output an induced unit-grid instance with at most $16K^2$ edges and
coordinate span $O(K^2)$. There is an explicit size-preserving bijection
between the covers of the two instances, in each budget at most $K$.
\end{theorem}
\begin{proof}
Mark all heights bearing horizontal edges and all columns bearing vertical
edges, with mark sets $Y,X$. A cover of size at most $K$ requires
$|X|,|Y|\le2K$ since each square contributes at most two on each axis.
The endpoints of every maximal horizontal segment must have their
columns in $X$: a placement covering the first or last unit edge cannot
overrun the segment and must have its corresponding vertical side at
the endpoint. The transposed statement applies to vertical segments.
Reject if either necessary condition fails. The empty case and $K=0$
are handled separately.

For each marked coordinate $x$, write $x=dq+r$, $0\le r<d$. Assign the used
remainders their ranks $r'$ in increasing order, starting at zero. Assign
used quotients $q'$ in increasing order, replacing each gap between
successive used quotients by $1$ if it was $1$ and by $2$ otherwise, starting
at zero. Let $D$ be the larger number of distinct used remainders on
the two axes. Use the same $D$ on both axes and map $x$ to $2(Dq'+r')$.
The mapping is strictly increasing on marks. A positive difference equals
$d$ before mapping precisely when the remainders agree and the quotients
are consecutive integers, precisely when the difference becomes $2D$.
Indeed all remainder differences are strictly smaller than a single block.
Different marked coordinates now have distance at least two.

Map the segment endpoints and expand the resulting segments into unit edges;
keep only vertices incident to those edges. The reconstructed graph is
induced. On an unmarked row vertices can only lie on marked columns
with gaps at least two. On a marked row, between consecutive marked
columns there is either a complete horizontal segment or no horizontal
vertex in the open gap; vertices from vertical segments lie only on the
marked columns and cannot create an edge across that gap. Apply the
same reasoning on columns. This covers every candidate unit adjacency.

Every corner of a legal placement lies at a pair of marked coordinates
because its vertical and horizontal incident boundary edges certify those
marks. Order, full segment presence, and the side-length comparison are
preserved; therefore the mapping gives a bijection of legal placements.
For coverage, replace every maximal segment by the occupied intervals
between successive marks on its varying axis. Each such atomic interval
has at least one unit edge, and every unit edge in it belongs to exactly
the same legal placements. These lists of incidences are preserved.
Consequently coverage and cardinality are preserved both ways.

The new side is $2D\le4K$. If the output contains more than $4K(2D)$
edges it cannot be covered within budget $K$, so reject that case.
Otherwise the edge count is at most $16K^2$. The mark sets are bounded
by the actual input edge count as well as $2K$; even before this final
test, the explicit reconstructed graph and its coordinates have size
polynomial in $|I|$, including when $K$ is binary.
\end{proof}

\section{A fixed number of allowed lengths}
\begin{theorem}
For a fixed number $t$ of allowed side lengths, solution-preserving
induced-grid compression has $O_t(K^{t+1})$ unit edges. If the number of
lengths is unrestricted, there is instead a solution-preserving
combinatorial representation with $O(K^2)$ atomic edge constraints and
$O(K^3)$ candidate placements.
\end{theorem}
\begin{proof}
Apply the mark-count and endpoint tests from the preceding proof.
Use variables for the coordinates on both axes and for the $t$ lengths.
Translate each axis to have its first mark at zero. Keep every comparison
between a positive mark difference on either axis and any allowed length:
equalities are unchanged, and a strict comparison is a weak comparison
with integer margin one. Require also successive mark and size gaps at
least one, and positive lengths. The original integer instance witnesses
feasibility. Minimize the sum of the nonnegative variables and take an
optimal rational vertex; a bounded objective sublevel set exists because
all variables are nonnegative. There are $N\le4K+t$ variables, and the
input rational linear program has polynomial size.

The coordinate columns in a basis matrix have the directed-incidence
pattern (each row has at most one $+1$ and one $-1$), hence every square
minor of those columns has absolute value at most one. This follows by
expanding along any row with at most one nonzero, or using the zero row
sum when all rows contain two opposite entries. Expand along the $t$
length columns; the basis determinant and length numerators in Cramer's
rule have magnitude at most $N^t$ because the right-hand side entries
are $0,\pm1$. The coordinate numerators have magnitude at most $N^{t+1}$,
using one additional replaced column. Multiplying by the absolute
nonzero determinant and then by two yields integral coordinates and
lengths, spacings at least two, and maximum length at most $2N^t$.
The segment argument and exact incidence correspondence still apply.
Reject when the reconstructed edge count exceeds $4K$ times the largest
new length. Otherwise there are at most $8K(4K+t)^t$ edges, as claimed
for fixed $t$. We make no assertion that every kernel must have this size.

For the second claim do not reconstruct unit edges. Each marked row or
column has at most $2K-1$ atomic intervals. Any legal square is determined
by its two marked columns and its bottom marked row, so there are
$O(K^3)$ candidates, each carrying its exact set of occupied atoms.
This is a combinatorial cover representation, not necessarily an
induced-grid instance of comparable size. A subset dynamic program on
the atom universe counts supports in $2^{O(K^2)}\operatorname{poly}(|I|)$
time by recording present atoms and propagating a cardinality polynomial.
\end{proof}

\section{Formal verification and reproducibility}
The accompanying Lean 4.19.0 sources use the standard Lean library.
\texttt{GridCoverStretch.lean} formalizes the fixed-side geometric
transfer: inducedness under the explicit staggered support hypotheses,
the legal-placement correspondence, exact budget equivalence,
and finite edge enumeration and size bounds.
\texttt{GridCoverCore.lean} checks the common-side compression distance
invariant, its numeric edge bound, atomic incidence-to-cover equivalence,
the forced-cell and residual vertex-cover correspondence, checkerboard
parity, and the residue-interface scan invariant. These parts are
kernel-checked without admitted proofs. In particular this statement
does not claim mechanization of the input-edge support of the prior
hardness reduction, K\H{o}nig's theorem, the full geometric compression,
the complete counting algorithms or their running times, or the
multi-length linear program. Those arguments remain in the text.
The supplement includes small independent finite comparisons; they
are not a substitute for the general proofs.

\section{Conclusion}
The original side-two decision problem sits inside a fixed-side
dichotomy, while the geometric order of unit-grid edges supports exact
counting and a cover-preserving kernel. We leave open the tightness
of the counting bounds and the counting complexity of general
induced unit-cell instances. Applications using XOR rather than union,
and rounding and repair results for specific strips, are distinct
problems and are not claimed here.

\section*{Provenance}
OpenAI ChatGPT contributed to the mathematical investigation, drafting, and preparation of the Lean and Python verification materials. The reproducibility section distinguishes kernel-checked lemmas from ordinary proofs and finite computational tests.

\end{document}